\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=20mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 880: A Short, Lean-Verified Proof by Adding One Point to Each Interval},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}

\newcommand{\N}{\mathbb N}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/880}{#1}}
\title[Erd\H{o}s Problem 880: Adding One Point to Each Interval]{Erd\H{o}s Problem 880:\\ A Short, Lean-Verified Proof by Adding One Point to Each Interval}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}

\makeatletter
\def\@settitle{\global\topskip14pt\relax \begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-5pt}}
\makeatother
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{Mathlib v4.37.1}}
\newcommand{\leanarchive}{\href{https://doi.org/10.5281/zenodo.25678749}{Lean archive on Zenodo}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of \problem{Erd\H{o}s Problem 880} that uses a significantly simpler construction and a more direct argument for exact order than the original proof by Hegyv\'ari, Hennecart and Plagne. We determine every sufficiently late block of restricted sums for a geometric family with one extra point per interval. For odd scale ratios $q\ge9$, bounded gaps occur one summand before eventual coverage.
\end{abstract}
\maketitle\vspace{-13pt}
\raggedbottom
\setlength{\abovedisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
For $A\subseteq\N=\{0,1,\ldots\}$ let $S_k(A)$ and $R_k(A)$ denote sums of at most $k$ terms with and without repetitions, respectively. The order is the least $k$ making $S_k(A)$ cofinite. All intervals consist of integers.
\begin{mainthm}
For every basis $A$ of order two, $R_2(A)$ meets every sufficiently late pair of consecutive integers. For any integer $q\ge4$ put
\[
 A_q=\{0\}\cup\bigcup_{i\ge0}\bigl([q^i,2q^i]\cup\{3q^i\}\bigr),\qquad b_j=\binom j2 .
\]
For $k\ge2$ and $M=q^i\ge k^2$,
\begin{equation}\label{exact}
 R_k(A_q)\cap[M,qM)=[M,qM)\cap[M,(2k+1)M-b_{k-1}].
\end{equation}
For $q\ge8$ the thresholds are
\[
 \min\{k:R_k(A_q)\text{ has bounded gaps}\}=\lfloor q/2\rfloor,\qquad
 \min\{k:R_k(A_q)\text{ is cofinite}\}=\lceil q/2\rceil.
\]

For $4\le q\le7$ both thresholds are $\lfloor q/2\rfloor$. For $h\ge3$ and $q=3h-1$, $A_q$ has order $h$. In each block $[M,qM)$ with $M\ge h^2$, $R_h(A_q)$ misses precisely the final $(h-2)M+b_{h-1}-1$ integers. In particular its gaps are unbounded.
\end{mainthm}
\begin{proof}
At order two every sufficiently large odd integer is represented and cannot be twice one summand.

Fix $q\ge4$ and $M=q^i\ge k^2$. The $k$ largest available terms below $qM$ are $3M,2M,2M-1,\dots,2M-k+2$. Their sum gives the upper bound in \eqref{exact}. For $1\le j\le k$ the sums of exactly $j$ distinct terms from $[M,2M]$ fill
\[
 I_j=[jM+b_j,\,2jM-b_j].
\]
Indeed, start with the $j$ smallest terms. Move the largest in unit steps to $2M$, the next to $2M-1$, and so on.

Now $I_1,I_2$ are adjacent, and $I_j,I_{j+1}$ overlap for $2\le j<k$ since $b_j+b_{j+1}=j^2\le(j-1)M$. Thus we cover $[M,2kM-b_k]$. Adding $3M$ to the first $k-1$ intervals covers $[4M,(2k+1)M-b_{k-1}]$. Since $2kM-b_k\ge4M-1$, this proves \eqref{exact}.

The last $\max\{0,(q-2k-1)M+b_{k-1}-1\}$ integers are missing. The count grows without bound if $q>2k+1$ and eventually vanishes if $q<2k+1$. At equality it is zero for $k=2,3$ and a positive constant for $k\ge4$. Since $qM$ starts the next block, these gaps never merge. For $k=1$, $R_1=A_q$ has unbounded gaps between $3M$ and $qM$, and $R_0=\{0\}$. This proves the thresholds.

Finally let $q=3h-1$. At any scale $M=q^i$, induction gives $[M,(3j-1)M]\subseteq S_j(A_q)$ for $j\ge1$. For $j=1$ this is clear. For $j\ge2$ one or two interval terms cover $[M,4M]$. Above $4M$ subtract $3M$ and apply induction. At $j=h$ consecutive scales meet. Yet $3(h-1)M+1<qM$ cannot be reached with $h-1$ terms, each necessarily at most $3M$. Substituting $k=h$ gives the stated gap count.
\end{proof}
\noindent\textit{Example.} For $q=11$ the order is four. In every late block $R_5$ misses just the last five integers and $R_6$ misses none.\par
\noindent\textit{Comparison.} The quadratic construction in~\cite[proofs of Theorems~3 and~4]{HHP} has restricted order exactly $2^{h-2}+h-1$, a stronger extremal lower bound. Here we locate all late gaps for each $k\ge2$. See~\cite{P} for a Lean proof using quadratic scales.\par\smallskip
\noindent{\footnotesize\textbf{Formal verification.} \leanarchive{}. In Lean~4.37.1 with \mathlibversion, \texttt{Book880.erdos\_880} proves the dichotomy~\cite{E}. \texttt{exact\_block} and \texttt{gap\_count} give the block and gap formulas. \texttt{thresholds\_all} proves both thresholds for every $q\ge4$, and \texttt{eleven} verifies the example. Lean kernel and Nanoda replay passed with only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{a60b7a2f2f6e65ba}.\par}
\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}

\end{document}